\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,tikz}
\definecolor{ink}{HTML}{183650}
\definecolor{sea}{HTML}{006961}
\definecolor{rust}{HTML}{AA4516}

\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Da Wu},pdftitle={Global Fluctuations and Asymptotic Enumeration Across the Contingency Table Phase Transition}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ii}{\mathrm i}
\newcommand{\Gam}{\Gamma_{\!*}}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\co}{\mathcal C}
\newcommand{\proofidea}{\noindent\textit{Proof idea.}\ }
\newcommand{\effect}{\smallskip\noindent\textit{Consequence.}\ }
\title{Global Fluctuations and Asymptotic Enumeration Across the Contingency Table Phase Transition}
\author{Da Wu}
\date{}
\begin{document}
\begingroup
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\bfseries \@title\par}
  \vspace{.8em}
  {\large \@author\par}
  \end{center}}
\makeatother
\maketitle
\endgroup
\begin{abstract}
Let $X$ be uniform on nonnegative integer matrices with $h$ margins $R$ and $n$ margins $D$ on each side, where $h\to\infty$, $h=o(n)$, $R/n\to b>0$ and $D=Cn+O(1)$ for $C>0$. We prove a local central limit theorem for the common total of the off-diagonal rectangles and a relative asymptotic formula for the number of tables across the phase transition. When $R-an=o(\sqrt{hn})$ with $a=C+\sqrt{C(1+C)}$, the variance is asymptotic to $hn\,a(1+a)/4$ and the expectation exceeds the typical total by $\sqrt{2}/3$ standard deviations in the limit. A cubic term in Fourier inversion with four prescribed block totals accounts for the shift. We also characterize asymptotic normality of deterministic linear statistics. For equal margins of positive limiting density the criterion is that no coefficient dominates after double centering. The corner partial sums interpolate between a Brownian sheet and a tied-down sheet.
\end{abstract}
\begingroup\small\setlength{\baselineskip}{10.9pt}\tableofcontents\endgroup
\clearpage

\section{Introduction}\label{intro}
How much of an exceptional row stays in the square where the exceptional rows and columns meet? For any fixed number of such rows, the sums outside the square have independent Gaussian limits after centering and scaling \cite[Theorem~1.4]{W}. Adding those limits suggests a variance for the total. At the center of the phase transition that prediction is too large by a factor of $4/3$.

The obstruction is an exact identity. The mass leaving the corner along the rows equals the mass leaving it along the columns. We prescribe this common total before applying Fourier inversion. The resulting formula gives both its fluctuations and the number of tables. It also allows us to decide which weighted sums have a Gaussian limit, even when the weights change with the size of the table.

\subsection{The Common Total}
Let $X$ be uniform on the nonnegative integer matrices with the same vector
\[
 (\underbrace{R,\ldots,R}_{h},\underbrace{D,\ldots,D}_{n})
\]
of row and column sums. The four parameters are positive integers and throughout
\begin{equation}\label{model}
 h\longrightarrow\infty,\qquad h=o(n),\qquad
 R/n\longrightarrow b>0,\qquad D=Cn+O(1),\quad C>0.
\end{equation}
Write $T_i=\sum_{j>h}X_{ij}$ and $U_i=\sum_{j>h}X_{ji}$ for $1\le i\le h$. Then
\[
 S=\sum_{i=1}^h T_i=\sum_{i=1}^h U_i,\qquad
 \sum_{i,j\le h}X_{ij}=hR-S .
\]
Write $q(u)=u/(1+u)$, $v(u)=u(1+u)$, and $w_u=\sqrt{v(u)}$. The typical means $x,y,z$ in the corner, sides and ordinary square are the unique positive solution of
\begin{equation}\label{eqmeans}
 hx+ny=R,\qquad hy+nz=D,\qquad q(y)^2=q(x)q(z).
\end{equation}
We always use the finite solution. Under the product of independent geometric laws with these means, $s_0$ below is the expected side total. Set
\begin{align}
 s_0&=hny,\qquad
 \sigma^2=\left(\frac{1}{h^2v(x)}+\frac{2}{hnv(y)}+\frac{1}{n^2v(z)}\right)^{-1},\label{sd}\\
 D_1&=hv(x)+nv(y),\qquad D_2=hv(y)+nv(z),\qquad
 p=\frac{hv(x)}{D_1},\qquad
 \beta(p)=2p\sqrt{\frac{1-p}{1+p}} .\label{p}
\end{align}
Thus $p$ is the fraction of the independent variance of an exceptional row contributed by its first $h$ entries. Let $\varphi$ denote the standard normal density.

\begin{theorem}[Local Law for the Total]\label{main}
Under \eqref{model}, with $t_k=(k-s_0)/\sigma$,
\begin{equation}\label{ll}
 \sup_{k\in\Z}\left|\sigma\Pp(S=k)-\varphi(t_k-\beta(p))\right|\longrightarrow0.
\end{equation}
Moreover, $(S-s_0)/\sigma-\beta(p)$ converges to a standard normal in distribution and in all moments. In particular
\[
 \E S=s_0+\sigma\beta(p)+o(\sigma),\qquad
 \Var S\sim\sigma^2,\qquad
 \frac{S-\E S}{\sigma}\ \Rightarrow\ N(0,1).
\]
\end{theorem}
\proofidea
Fix $S=k$. This determines all four block totals. Their Gaussian coordinates in the resulting Fourier integral are independent. Moving the target introduces a linear phase which interacts with the linear part of a cubic correction. Lemma~\ref{central} evaluates the integral, including this interaction. Lemma~\ref{tail} gives summable tails by changing the means in all four blocks together. Section~\ref{sum} combines the estimates.

\effect
Put $a=C+\sqrt{C(1+C)}$. In the central window $R-an=o(\sqrt{hn})$ we have $p\to1/3$. The standardized displacement $\beta(1/3)=\sqrt2/3$ is nonzero even with the \emph{finite} typical center. The shift has the opposite sign for the corner mass. Table~\ref{regimes} compares the total with a single row. The limits follow from Lemma~\ref{scales} and the row variance derived in Section~\ref{process}.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}lcccc@{}}
\toprule
Regime & $\lim p$ & $\Var T_1\sim$ & $\Var S\sim$ & $\lim(\E S-s_0)/\sigma$\\
\midrule
$b<a$ & $0$ & $hv(x_b)$ & $h^2v(x_b)$ & $0$\\
$R-an=o(\sqrt{hn})$ & $1/3$ & $nv(a)/3$ & $hnv(a)/4$ & $\sqrt2/3$\\
$b>a$ & $1$ & $nv(a)$ & $hnv(a)/2$ & $0$\\
\bottomrule
\end{tabular}
\caption{One row and the aggregate. Below the transition $q(x_b)=q(b)^2/q(C)$. The middle line describes the center. Equations~\eqref{p} and~\eqref{window} cover the rest of the window.}\label{regimes}
\end{table}

\subsection{Counting Tables}
Let $N$ be the total number of tables and $N_k$ the number with $S=k$. Define
\begin{align}
 g(u)&=(1+u)\log(1+u)-u\log u,\qquad
 G=h^2g(x)+2hng(y)+n^2g(z),\label{G}\\
 \Gam&=\frac{(2\pi)^{-(h+n)}D_1^{1-h}D_2^{1-n}}{hn\, w_x v(y) w_z},
 \qquad \Gamma=\sqrt{2\pi}\,\sigma\Gam,\label{gamma}\\
 c_C&=\frac13-\frac1{6v(C)},\qquad
 F(p)=p^2-\frac23p^3,\qquad
 J(p)=F(p)+\frac12\beta(p)^2 .\label{F}
\end{align}
All logarithms are natural. In particular the powers in \eqref{gamma} use the exact values of $D_1,D_2$.

\begin{theorem}[Asymptotic Enumeration]\label{count}
Under \eqref{model},
\begin{equation}\label{N}
 N=(1+o(1))\,e^G\Gamma\exp\{c_C+J(p)\}.
\end{equation}
Uniformly for $|t_k|\le L$, for each fixed $L$,
\begin{equation}\label{Nk}
 N_k=(1+o(1))\,e^G\Gam
 \exp\{c_C+F(p)-t_k^2/2+\beta(p)t_k\}.
\end{equation}
\end{theorem}
\proofidea
The independent geometric law gives each feasible table mass $e^{-G}$. To count tables we need the absolute normalization of the integral in Lemma~\ref{central}. A bound that loses a power of $n$ on the complement of its central region would be insufficient for slowly growing $h$. Lemma~\ref{outer} controls that complement on the scale of $h$. In Section~\ref{sum} the integral of the displaced Gaussian supplies the extra term $\beta(p)^2/2$ in \eqref{N}.

\effect
The correction $J(p)$ tends to $0$ below threshold and $1/3$ above it. At the center $F(1/3)=7/81$ and $J(1/3)=16/81$. Corollary~\ref{slice} gives a relative estimate even for totals a fixed fraction of $hn$ away from $s_0$, provided the new corner and side means stay bounded below. Section~\ref{logcount} extracts an $h^2\log(n/h)$ term in the supercritical logarithm and half this term at the center. The supercritical term exceeds the remainder in the preprint version of \cite[Theorem~2.1(ii)]{LP} for $h=\lfloor n^\delta\rfloor$, $1/2<\delta<1$.

\subsection{Which Weighted Sums Are Gaussian?}\label{weighted}
For this statement, write $u_e$ for the typical mean in cell $e$, $w_e=\sqrt{v(u_e)}$ and $\widehat X_e=(X_e-u_e)/w_e$. For a deterministic array $b'$ consider $\sum_e b'_e\widehat X_e$. A row or column $L$ gives the identity $\sum_{e\in L}w_e\widehat X_e=0$. Let $b^\perp$ be the orthogonal projection of $b'$ onto
\[
 \mathcal H=\{f:\ \textstyle\sum_{e\in L} w_e f_e=0\text{ for every row or column } L\},
\]
using the ordinary Euclidean inner product on cells. This projection leaves the statistic unchanged. When $b^\perp\ne0$ put $b^*=b^\perp/\norm{b^\perp}_2$. For example, for a raw sum $\sum a_e X_e$ start with $b'_e=a_e w_e$ and subtract the deterministic typical value $\sum a_e u_e$.

\begin{theorem}[A Criterion for Gaussian Fluctuations]\label{linear}
Under \eqref{model}, for every sequence of such nonzero projections let $Y=\sum_e b_e^*\widehat X_e$. Then $\Var Y=1+o(1)$ and
\[
 Y-\E Y\ \Rightarrow\ N(0,1)
 \qquad\Longleftrightarrow\qquad \norm{b^*}_\infty\longrightarrow0 .
\]
More precisely, with $a_4(u)=6+1/v(u)$,
\begin{equation}\label{fourth}
 \E(Y-\E Y)^4-3(\Var Y)^2=\sum_e a_4(u_e)(b_e^*)^4+o(1).
\end{equation}
\end{theorem}
\proofidea
Only one direction in $\mathcal H$ can change the four block totals. For the converse, a Taylor approximation requiring small coefficients would assume the very condition we must prove. Lemma~\ref{central} retains the full moment generating function of the orthogonal part. Proposition~\ref{contrast} separates this part from the common total. Its geometric fourth cumulants are positive and cannot cancel. Section~\ref{linearproof} proves both directions.

\effect
For a uniform $m\times m$ table with common margin $d_m$ and $d_m/m\to C>0$, the projection just subtracts the row and column averages of the coefficient matrix and adds back the grand average. The diagonal sum has a Gaussian limit after standardization. The sum of a row with one cell omitted has exactly the centered fluctuations of the negative of that cell. Corollary~\ref{equal} and Figure~\ref{projection-figure} give the criterion and the calculation.

For the margins in \eqref{model}, a sum of $k$ prescribed diagonal cells in the corner, $1\le k\le h$, has a Gaussian limit after standardization exactly when $k\to\infty$.

\subsection{A Limit for the Whole Corner}
On the mesh $\{0,1/h,\ldots,1\}^2$ define
\[
 Z_h(s,t)=\frac{1}{h w_x}\sum_{i\le hs,\ j\le ht}(X_{ij}-x)
\]
and interpolate bilinearly. Write $K(s,s')=\min(s,s')-ss'$. A tied-down Brownian sheet $W^\circ$ is a continuous centered Gaussian field with covariance $K(s,s')K(t,t')$. Let $B_1,B_2$ be standard Brownian bridges, and let $Z$ be a standard normal, all four objects independent.

\begin{theorem}[Corner Process]\label{field}
If \eqref{model} holds and $p\to p_0\in[0,1]$, then in $C([0,1]^2)$ with the uniform norm,
\begin{align}
 Z_h(s,t)\ \Rightarrow\ 
 W^\circ(s,t)&-\sqrt{1-p_0}\,[tB_1(s)+sB_2(t)]\notag\\
 &-st\sqrt{\frac{1-p_0}{1+p_0}}\,[Z+\beta(p_0)].\label{sheet}
\end{align}
Replacing $x$ by $\E X_{11}$ removes the deterministic drift.
\end{theorem}
\proofidea
The row and column sums within the corner fluctuate, so double centering the rectangle indicator discards three terms of interest. Section~\ref{process} keeps both one-dimensional contrasts and the common total. Lemma~\ref{central} controls their interaction with the field, and Proposition~\ref{contrast} gives the moment bound for tightness.

\effect
At $p_0=0$ the covariance is $\min(s,s')\min(t,t')$, that of a Brownian sheet. At $p_0=1$ all four edges are pinned. Between these cases the upper and right edges share a random endpoint. Even when the endpoint disappears on this scale, Theorem~\ref{main} resolves it on the finer scale $\sigma$.

\subsection{Previous Results and Guide to the Proof}
\noindent\textit{A large entry and a large block.}
Barvinok \cite[Section~1.6]{Bar} considered one exceptional row and column. In his example the independence table has bounded entries, while the corresponding cell of the typical table grows linearly. Dittmer, Lyu and Pak \cite{DLP} studied the random table with $h=\lfloor n^\delta\rfloor$, $R=\lfloor BCn\rfloor$ and $D=\lfloor Cn\rfloor$, where $0<\delta<1$. Their critical value is $B_c=a/C$, and their Conjecture~3.1 concerns $T_1$ in our notation. Lyu and Mukherjee \cite[Proposition~7.3]{LM} analyze the transition of the typical table for more general entry laws. In the binary case, the cap on entries precludes a diverging corner mean. See \cite{WuBin,WuBinCount} for entry laws and enumeration in that setting.

For the present margins \cite[Theorem~1.4]{W} gives joint normal limits for any fixed number of side sums. The variance scale there is
\begin{equation}\label{d}
 d^2=\left(\frac1{hv(x)}+\frac1{nv(y)}\right)^{-1}.
\end{equation}
For the common total, $\sigma^2/(hd^2)=1/(1+p)+o(1)$. Thus summing the independent limiting variables would give the wrong answer whenever $p$ has a positive limit. Section~\ref{process} identifies the small covariances responsible for this difference. We make no assertion for bounded $h$. For instance, at $h=1$ and $b<a$ the corner has a geometric limit \cite[Theorem~1.1]{W}.

\smallskip\noindent\textit{Enumeration.}
Canfield and McKay \cite{CM} obtained asymptotic counts for equal margins. The Gaussian and higher-order terms for smooth margins are due to Barvinok and Hartigan \cite[Theorem~1.3]{BH}. Their smoothness condition requires comparable typical means. It holds for $b<a$, the setting of \cite[Section~2]{WuNote}, and fails when $x$ diverges while $z$ stays bounded. Lyu and Pak \cite{LP} identified the phase transition in the second term of $\log N$. Section~\ref{logcount} compares the next terms on either side of the transition with the formulas in \href{https://arxiv.org/abs/2009.10810v1}{arXiv:2009.10810v1}.

For fixed $b>a$, \eqref{N} agrees with \cite[Proposition~5.3 and (22)]{W2}. To treat the entire transition we adapt the localization method of \cite[Section~5]{W2}. Four independent block angles let us prescribe the total. Two estimates for the exceptional vertices cover the change in their variance, and the bounds remain valid under real exponential weights. We give the proof independently of the limit theorems in \cite{W,W2}.

\smallskip\noindent\textit{Linear statistics and random surfaces.}
For equal margins, \cite[Theorems~1.1, 1.2 and 1.4]{U} studies geometric approximation and convergence of moments. Total variation estimates for selected entries \cite{W2} give one route to limit laws for sums over sparse sets. A criterion for arbitrary linear statistics must also account for deterministic relations among the entries. For example, a dense array of weights can differ from a sum of row and column weights at just one cell.

Duan, Lyu and Powell \cite[Theorems~2.10, 2.12 and Corollary~2.14]{Duan} prove a central limit theorem with projected variance for fixed bounded tests under their regularity assumptions, and functional limits including a Brownian pillow in the independence case. Their conditioned Poisson law, with equal means before conditioning, weights a table in a margin class proportionally to $\prod_e 1/X_e!$. Here we condition geometric variables to obtain the uniform law. Theorem~\ref{linear} permits arbitrary sequences of test arrays and gives a converse. Theorem~\ref{field} concerns a vanishing fraction of the rows and columns whose sums inside the corner fluctuate.

Donati-Martin and Rouault \cite[Theorem~1.1]{DR} obtained a tied-down limit, with a symmetry-dependent factor, for sums of squared moduli of entries of Haar matrices. Here both the law of the entries and the source of the boundary conditions differ. The total at the corner of the process in \eqref{sheet} changes continuously on the critical scale.

\smallskip\noindent\textit{Reading guide.}
Section~\ref{scalesection} derives the scales and explains the log-count comparison. Section~\ref{reduction} reduces the theorems to two integral estimates and proves the tail bound. Sections~\ref{localization} and~\ref{expansion} prove the estimates. Section~\ref{process} gives the functional limit and the covariance formulas.

\section{Scales and the Logarithm of the Count}\label{scalesection}
\subsection{The Critical Window}
Along the line of means $x_l=(hR-l)/h^2$, $y_l=l/(hn)$, $z_l=(nD-l)/n^2$ for $0<l<\min(hR,nD)$, write $G(l)$ for \eqref{G} at these means. As $g'(u)=-\log q(u)$ and $g''(u)=-1/v(u)$,
\begin{equation}\label{curvature}
 G'(l)=\log\frac{q(x_l)q(z_l)}{q(y_l)^2},\qquad
 -G''(l)=\frac1{h^2v(x_l)}+\frac2{hnv(y_l)}+\frac1{n^2v(z_l)} .
\end{equation}
The derivative decreases from $+\infty$ to $-\infty$. Its zero is $s_0$. This proves existence and uniqueness in \eqref{eqmeans}. Averaging over permutations within groups and using strict concavity shows that these means maximize the sum of $g$ over all entries of real tables with the given margins, with $g(0)=0$.

\begin{lemma}[Scales]\label{scales}
We have $z\to C$, $y\to\min(b,a)$, $\liminf x>0$ and $x=O(n/h)$. If $b<a$ then $x\to x_b$, where $q(x_b)=q(b)^2/q(C)$. If $b>a$ then $x\sim (b-a)n/h$. If $b=a$ then $x\to\infty$. Put $r=(R-an)/\sqrt{hn}$. When $r\to r_0\in\R$,
\begin{equation}\label{window}
 x\sqrt{h/n}\to u=\frac{r_0+\sqrt{r_0^2+2v(a)}}2,\qquad
 p\to\frac{u^2}{u^2+v(a)},\qquad
 \frac{\sigma^2}{hn}\to\frac{u^2v(a)}{v(a)+2u^2}.
\end{equation}
For $r\to-\infty$ or $+\infty$ the respective limits of $p$ are $0$ and $1$.
\end{lemma}
\begin{proof}
Since $y\le R/n$, $z\to C$. Write $A(t)=t+\sqrt{v(t)}$, so $q(A(t))^2=q(t)$. We have $y\le A(z)$. Along any subsequence of bounded $x$, $y\to b$ and $q(x)\to q(b)^2/q(C)<1$. Along any subsequence with $x\to\infty$ we have $y\to a$, hence $b\ge a$. This proves the first assertions.

If $b=a$, use $(\log q)'=1/v$ and
$\log q(A(z))-\log q(y)=\tfrac12\log(1+1/x)$ to get
$A(z)-y=(v(a)+o(1))/(2x)$. Also $A(z)=a+O(h/n)$. Thus $u_n=x\sqrt{h/n}$ satisfies
\[
 r=u_n-\frac{v(a)+o(1)}{2u_n}+O(\sqrt{h/n}).
\]
For bounded $r$ the positive solution stays in a compact subinterval of $(0,\infty)$. For diverging $r$ the solution tends to zero or infinity according to the sign. Substitution proves the lemma.
\end{proof}

We will use the identities, valid along every sequence in \eqref{model},
\begin{equation}\label{ratios}
 \frac{\sigma^2}{hd^2}=\frac{1}{1+p+hd^2/(n^2v(z))}
 =\frac{1}{1+p}+o(1),\qquad
 \frac{\sigma^2}{h^2v(x)}=\frac{1-p}{1+p}+o(1).
\end{equation}
Indeed $d^2=(1-p)hv(x)=pnv(y)$ and $hd^2/n^2=O(h/n)$. In particular $\sigma\to\infty$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,x=5.1cm,y=3.1cm]
\foreach \j in {0,1}{
 \begin{scope}[shift={({1.43*\j},0)}]
 \foreach \y in {0,.5,1}{\draw[gray!28] (0,\y)--(1,\y);}
 \draw[ink,->] (0,0)--(1.09,0) node[right] {$p$};
 \draw[ink,->] (0,0)--(0,1.13);
 \draw[ink!55,densely dotted] (1/3,0)--(1/3,1);
 \foreach \x/\l in {0/0,.333333/{1/3},1/1}{\node[below] at (\x,0) {$\l$};}
 \node[left] at (0,.5) {$0.5$};
 \node[left] at (0,1) {$1$};
 \end{scope}}
\draw[sea,very thick] plot[domain=0:1,samples=100] (\x,{1/(1+\x)});
\node[sea] at (.56,.95) {$\sigma^2/(hd^2)$};
\fill[sea] (1/3,.75) circle(1.7pt);
\begin{scope}[shift={(1.43,0)}]
\draw[rust,very thick] plot[domain=0:1,samples=130] ({1-\x*\x},{2*(1-\x*\x)*\x/sqrt(2-\x*\x)});
\fill[rust] (1/3,.471405) circle(1.7pt);
\node[rust] at (.62,.81) {$\beta(p)$};
\end{scope}
\end{tikzpicture}
\caption{Limiting variance relative to $h$ independent rows (left) and the displacement from the typical total in standard deviations (right). The dotted line marks $R-an=o(\sqrt{hn})$, where the two values are $3/4$ and $\sqrt2/3$.}\label{figscale}
\end{figure}

\subsection{A Logarithmic Term from the Corner}\label{logcount}
We isolate the logarithmic contribution of the corner. The comparison with the preprint at the end of this section can be checked without the Fourier estimates. Define
\[
 C_n=D/n,\quad a_n=A(C_n),\quad b_n=R/n,\quad
 H_n(t)=2g(t)-t g'(C_n).
\]
Retaining $C_n$ avoids an $O(n)$ ambiguity when $h$ is small.

\begin{proposition}[Entropy Expansion]\label{logprop}
For $b>a$,
\begin{equation}\label{superlog}
 \frac{G-n^2g(C_n)-hnH_n(a_n)}{h^2}
 =\log(n/h)+1+\log(b-a)-\frac{a^2}{2v(C)}+o(1).
\end{equation}
If $r\to r_0\in\R$, the same left side equals
\begin{equation}\label{critlog}
 \tfrac12\log(n/h)+1+\log u-\frac{(u-r_0)^2}{v(a)}-\frac{a^2}{2v(C)}+o(1).
\end{equation}
For $b<a$,
\[
 \frac{G-n^2g(C_n)-hnH_n(b_n)}{h^2}
 =\log(1+x_b)-\frac{b^2}{2v(C)}+o(1).
\]
The same formulas hold for $\log N-\log\Gamma$ in place of $G$. If $n\log n=o(h^2)$ they also hold for $\log N$.
\end{proposition}
\begin{proof}
Taylor expansion in $z=C_n-hy/n$ gives
\[
 G=n^2g(C_n)+hnH_n(y)+h^2\left[g(x)-\frac{y^2}{2v(C_n)}\right]+O(h^3/n).
\]
Here $H_n'(a_n)=0$. When $b>a$ we have $y-a_n=O(h/n)$ by the logarithmic identity in Lemma~\ref{scales}. Thus replacing $H_n(y)$ by $H_n(a_n)$ costs $o(h^2)$ in $G$. Now $g(x)=1+\log x+o(1)$. In the window, $(y-a_n)\sqrt{n/h}\to r_0-u$, so the second derivative $H_n''(a_n)=-2/v(a_n)$ contributes the additional square in \eqref{critlog}. Below the transition use $y=b_n-hx/n$, $H_n'(b_n)\to g'(x_b)$, and $g(x_b)-x_bg'(x_b)=\log(1+x_b)$.

The assertion for $\log N-\log\Gamma$ follows from Theorem~\ref{count}. For the last assertion alone the entropy bound of Barvinok stated in \cite[Theorem~3.2]{LP} gives $|\log N-G|=O(n\log n)$, since the table has $2(h+n)$ lines and total mass $O(n^2)$.
\end{proof}

\noindent\textit{Comparison with the preprint.}
Take $n=m^4$, $h=m^3$, $R=3n$, $D=n$. This is $\delta=3/4$, $B=3$, $C=1$ in \cite{LP}. Since $a=1+\sqrt2<3$, \eqref{superlog} gives
\[
 \lim_{m\to\infty}
 \frac{\log N-n^2g(1)-hn[2g(a)-a\log 2]}{m^6\log m}=1 .
\]
The remainder $O(n^{2\delta}+n\log n)$ in \cite[Theorem~2.1(ii), arXiv v1]{LP} would give zero. The discrepancy is visible already in the last expansion in the proof of Proposition~3.4 there. The corner mean grows as $(3-a)m$, so its entropy per cell grows as $\log m$. The leading two terms and the saturation of the second coefficient are unchanged. At $B=B_c$ the expression for $E$ in part (i) of that preprint has a zero denominator. Formula~\eqref{critlog} gives a separate expansion at this endpoint.

There is also a normalization issue below threshold. Writing $b=BC$ and $B_c=a/C$, the odds equation gives
\[
 x_b=\frac{q(BC)^2}{q(C)-q(BC)^2}
     =\frac{B^2(C+1)}{(B_c-B)(B_c+B-2)}
\]
as in \cite[Lemma~2.4]{WuNote}. In \cite[Theorem~2.1(i), arXiv v1]{LP} the displayed $E$ equals $Cx_b$. The part of the coefficient depending on $E$ is $g(E)-E g'(x_b)$, uniquely maximized at $x_b$. For example, $B=1$, $C=2$ gives equal margins with limiting mean $2$, while the displayed $E$ is $4$. Replacing $E$ by $x_b$ gives the subcritical coefficient above. For $\delta>1/2$ the difference for $C\ne1$ exceeds the stated error.

\section{Reduction to Four Block Totals}\label{reduction}
We first express both counts as probabilities under one product law. Prescribing the common total leaves two kinds of fluctuations to analyze. The four block totals move together as $k$ varies, while contrasts within the blocks can fluctuate even with $k$ fixed. Lemma~\ref{central} separates these contributions. We derive the main results from that lemma and a bound valid for every $k$.
\subsection{The Augmented Constraints}
In block notation $a,b$ are local indices ranging over $1,2$. Write $m_1=h,m_2=n$, with row sets $I_1,I_2$ and column sets $J_1,J_2$ in their natural order. For a cell $e$ in block $ab$ put $u_e=u_{ab}$, where
\[
 (u_{ab})=\begin{pmatrix}x&y\\y&z\end{pmatrix},\qquad
 w_e=w_{ab}=\sqrt{v(u_{ab})},\qquad c_{ab}=m_am_b w_{ab}^2 .
\]
Let $Q$ be the product measure with masses $(1-q(u_e))q(u_e)^j$, $j=0,1,\ldots$, on cell $e$. Denote the margin event by $\mathcal A$ and its intersection with $\{S=k\}$ by $\mathcal A_k$. Figure~\ref{blocks} shows the four block totals on $\mathcal A_k$ and their deviations from the typical values.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \offset/\name in {0/Totals,4.3/Deviations,8.6/Variances under $Q$}{
\begin{scope}[shift={(\offset,0)}]
\fill[sea!10] (0,1)--(0,2)--(1.75,2)--(1.75,1)--cycle;
\fill[sea!10] (1.75,0) rectangle (3.5,1);
\draw[ink] (0,0) rectangle (3.5,2) (1.75,0)--(1.75,2) (0,1)--(3.5,1);
\node[ink] at (1.75,2.37) {\name};
\end{scope}}
\foreach \x/\a/\b/\c/\d in {0/{hR-k}/k/k/{nD-k},4.3/{-\ell}/{+\ell}/{+\ell}/{-\ell},8.6/{c_{11}}/{c_{12}}/{c_{21}}/{c_{22}}}{
\begin{scope}[shift={(\x,0)}]
\node at (.875,1.5) {$\a$};\node at (2.625,1.5) {$\b$};
\node at (.875,.5) {$\c$};\node at (2.625,.5) {$\d$};
\end{scope}}
\end{tikzpicture}
\caption{Fixing the total $k$ fixes all four blocks' sums. Here $\ell=k-s_0$. The independent variances appear in the right panel. The two side blocks contribute twice to the inverse variance in \eqref{sd}. Areas are schematic.}\label{blocks}
\end{figure}

As $\log q(u_e)$ is additive in row and column parameters by \eqref{eqmeans}, every table on $\mathcal A$ has the same $Q$-mass. Its log mass equals that at the real mean array, namely $-G$. Thus
\begin{equation}\label{mass}
 Q(\mathcal A_k)=e^{-G}N_k,\qquad Q(\mathcal A)=e^{-G}N.
\end{equation}
To keep track of the fluctuations within a block, call a deterministic real array $f$ a contrast if
\begin{equation}\label{contrastdef}
 \sum_{e\in I_a\times J_b}f_e=0\quad(a,b=1,2),
 \qquad \sum_{e\in L} w_e f_e=0\quad\text{for every row or column }L .
\end{equation}
Put $Y_f=\sum_e f_e(X_e-u_e)/w_e$ and use the counting measure for $\norm f_2$. Under $Q$ its variance is $\norm f_2^2$. Write $M_f(s)=\E_Q e^{sY_f}$. For $\norm f_2\le K$ and sufficiently small $|s|$ we have
\[
 0\le\log M_f(s)\le K' s^2\norm f_2^2.
\]
The lower bound is Jensen's inequality. For the upper bound, expand the logarithm of each centered geometric moment generating function to second order at zero and sum over the cells. The uniform disk for this expansion is given in Section~\ref{realmarks}.

\begin{lemma}[Central Integral]\label{central}
Fix $K,L>0$. For each fixed real $s$ sufficiently close to zero, depending on $K$ and a positive lower bound for the means, uniformly over contrasts $\norm f_2\le K$ and integers $k$ with $|t_k|\le L$,
\begin{equation}\label{centralformula}
 \frac{\E_Q[\one_{\mathcal A_k}\exp(sY_f)]}{\Gam}
 =M_f(s)\exp\{c_C+F(p)-t_k^2/2+\beta(p)t_k\}+o(1).
\end{equation}
\end{lemma}
Section~\ref{expansion} proves this lemma. We next establish the global bound needed to sum it. We use a modulus estimate proved in Section~\ref{localization}. Its proof requires no probability estimate from this section.

\subsection{Changing the Means and Bounding Both Tails}
Use primes for quantities at any positive block means $x',y',z'$ with $x'$ bounded below and $y',z'$ in a fixed compact subinterval of $(0,\infty)$. In particular define $\Gam'$ by \eqref{gamma} with these means. For an arbitrary $f'$ of norm at most two, the estimate we need is
\begin{equation}\label{needed}
 \E_{Q'}\left[\one_{\mathcal A_k}\exp(sY'_{f'})\right]\le K\Gam'
 \qquad(|s|\le s_*,\ k\in\Z)
\end{equation}
for some fixed $s_*>0$. The target need not be the expectation and $f'$ need not be a contrast. See Corollary~\ref{modulus}.

\begin{lemma}[Exponential Tails]\label{tail}
For any fixed $A>0$ and any contrast with $\norm f_2\le1$,
\[
 \E_Q[\one_{\mathcal A_k}\exp(sY_f)]
 \le K_A\Gam e^{-A|t_k|}\qquad (|s|\le s_*).
\]
\end{lemma}
\begin{proof}
Take $l=s_0\pm 2A\sigma$, choosing the sign toward $k$, and use $Q'$ with the real means $x_l,y_l,z_l$ of Section~\ref{scalesection}. Since
$\sigma\le \min(h w_x,\sqrt{hn}\,w_y,n w_z)$, the relative changes of the three means are respectively $O_A(1/h)$, $O_A(1/\sqrt{hn})$, $O_A(1/n)$. The same holds for the variances. For $D_1$ the relative change is $O_A(1/h)$. For $D_2$ it is $O_A(1/n)$ since the term involving $y$ has relative weight $O(h/n)$. This proves $\Gam'/\Gam=O_A(1)$ despite the powers in \eqref{gamma}. Take $f'_e=f_e w'_e/w_e$. Then $Y'_{f'}=Y_f$ by the block sums in \eqref{contrastdef}, and $\norm{f'}_2\le2$ eventually.

On $\mathcal A_k$ the log mass under $Q'$ is exactly $-G(l)-(k-l)G'(l)$ by the four block totals. Thus the log likelihood ratio of $Q$ to $Q'$ equals
\[
 G(l)-G(s_0)+(k-l)G'(l).
\]
The first difference is nonpositive. Uniformly on the segment from $s_0$ to $l$, $G''=-(1+o(1))/\sigma^2$ by \eqref{curvature} and the relative bounds above. Thus
\[
 (k-l)G'(l)=-(2A+o(1))(|t_k|-2A)\le K_A-A|t_k|.
\]
The error in the coefficient is independent of the distance to $k$. This proves the bound by \eqref{needed}.
\end{proof}

\subsection{Summing over the Lattice}\label{sum}
\begin{proof}[Proof of Theorems~\ref{main} and~\ref{count} given Lemma~\ref{central} and Corollary~\ref{modulus}]
Set $f=0$ in \eqref{centralformula}. By \eqref{mass} this gives \eqref{Nk}. As $\sigma\to\infty$ the grid $t_k$ has mesh $1/\sigma$. Riemann sums on compact intervals, followed by Lemma~\ref{tail} on their complements, give
\[
 \frac{Q(\mathcal A)}{\sigma\Gam}
 =e^{c_C+F(p)}\int_\R e^{-t^2/2+\beta(p)t}\,dt+o(1)
 =\sqrt{2\pi}\, e^{c_C+J(p)}+o(1).
\]
Here the compact-interval errors are uniform since $\beta$ is bounded. This proves \eqref{N}. Dividing gives \eqref{ll} on compacts and the exponential bound extends it to all $k$. The same sums with any polynomial weight give convergence of all moments after translation by $\beta(p)$, and tightness and compact-interval convergence give the asserted normal law.
\end{proof}

\begin{proposition}[Joint Contrasts]\label{contrast}
Put $Z_*=(S-s_0)/\sigma-\beta(p)$. For $\norm f_2\le K$ satisfying \eqref{contrastdef} and for fixed $s,r$ near zero,
\begin{equation}\label{mgf}
 \E \exp(sY_f+rZ_*)=M_f(s)\exp(r^2/2)+o(1).
\end{equation}
All joint moments differ by $o(1)$ from those of $Y_f$ under $Q$ paired with an independent standard normal. For arbitrary contrasts and fixed $j\ge1$,
$\E|Y_f|^j\le K_j\norm f_2^j$.
\end{proposition}
\begin{proof}
Multiply \eqref{centralformula} by $\exp(r(t_k-\beta(p)))$ and sum as above. For small $s$ and bounded $r$, Lemma~\ref{tail} applies after scaling, with $A>|r|+1$. The bound on $M_f(s)$ preceding Lemma~\ref{central} controls the product factor. Division by the margin probability gives \eqref{mgf}.

Both sequences of pairs have bounded absolute exponential moments at a fixed positive argument, by taking all sign choices. From any subsequence take a further subsequence on which both laws converge weakly. The moment generating functions pass to the limits on a smaller neighborhood by uniform integrability. By uniqueness the two limiting laws agree, and uniform integrability gives convergence of each moment to the same limit. This proves the moment comparison. Scale the exponential bound for unit vectors to prove the last assertion.
\end{proof}

\subsection{Projection and the Fourth Cumulant}\label{linearproof}
Use $\epsilon_{11}=\epsilon_{22}=-1$ and $\epsilon_{12}=\epsilon_{21}=1$. In block $ab$ set
\[
 \omega_e=\frac{\sigma\epsilon_{ab}}{m_a m_b w_{ab}} .
\]
The line constraints follow from the zero sums of the signs. Since $\sum_{ab}1/c_{ab}=\sigma^{-2}$, we have $\norm\omega_2=1$ and on $\mathcal A$
\[
 \sum_e\omega_e\widehat X_e=\sigma(S-s_0)\sum_{ab}1/c_{ab}=(S-s_0)/\sigma.
\] Also $\norm\omega_\infty\le 1/h$ for large $n$, by $\sigma\le\sqrt{c_{ab}}$. For any $v'\in\mathcal H$ the block sums of $w_e v'_e$ have zero row and column sums as a two by two matrix, and hence are proportional to $(\epsilon_{ab})$. Thus the block-constant projection of $v'$ is proportional to $\omega$. The orthogonal remainder satisfies \eqref{contrastdef}.

\begin{proof}[Proof of Theorem~\ref{linear}]
Write $b^*=f+\alpha\omega$, where $\alpha=\langle b^*,\omega\rangle$. We have $Y-\alpha\beta(p)=Y_f+\alpha Z_*$. By Proposition~\ref{contrast} its moments differ by $o(1)$ from those of the sum of the independent product statistic and an independent normal of variance $\alpha^2$. This gives
\[
 \E Y=\alpha\beta(p)+o(1),\qquad \Var Y=\norm f_2^2+\alpha^2+o(1)=1+o(1).
\]
For a geometric variable of mean $u$, the log moment generating function is $-\log(1+u-ue^t)$. Its second derivative at zero is $v(u)$ and its fourth derivative is $v(u)(1+6v(u))$. Standardization thus gives $a_4(u)$. Since cumulants add under independence and a Gaussian has zero fourth cumulant, the comparison of moments up to order four gives
\[
 \E(Y-\E Y)^4-3(\Var Y)^2=\sum_e a_4(u_e) f_e^4+o(1).
\]
Here all the comparison moments are bounded and $|\alpha|\le1$, so expanding a fourth power preserves the $o(1)$ error.

If $u_e\ge u_*>0$ then $A_4=\max_e a_4(u_e)\le 6+1/v(u_*)$. Since both vectors have Euclidean norm at most one, factoring the difference of fourth powers gives
\[
 \left|\sum_e a_4(u_e)\big[(b_e^*)^4-f_e^4\big]\right|
 \le 2 A_4\norm{\alpha\omega}_\infty
       \sum_e\big[(b_e^*)^2+f_e^2\big]\le \frac{4 A_4}{h}.
\]
This proves \eqref{fourth}. If $Y-\E Y$ converges in distribution to a standard normal, then its fourth moment converges to three by the uniform exponential bound in the proof of Proposition~\ref{contrast}. Thus its fourth cumulant tends to zero. The bounds
\[
 6\norm{b^*}_\infty^4
 \le \sum_e a_4(u_e)(b_e^*)^4
 \le A_4\norm{b^*}_\infty^2
\]
show that the fourth cumulant vanishes asymptotically exactly when the largest coefficient does. In particular the condition is necessary.

Conversely if $\norm{b^*}_\infty\to0$ then $\norm f_\infty\to0$ and
$\log M_f(s)=s^2\norm f_2^2/2+O_s(\norm f_\infty\norm f_2^2)$
near zero by the uniform expansion. Apply \eqref{mgf} along subsequences on which $\alpha$ converges. The uniform exponential bound controls $\E[|Z_*|e^{sY_f+rZ_*}]$ on a smaller neighborhood, so we can take $r=s\alpha$ there. The quadratic terms add to $s^2/2$ since $\norm f_2^2+\alpha^2=1$. Since $\E Y-\alpha\beta(p)=o(1)$, the centered moment generating functions converge to $\exp(s^2/2)$ near zero on every such subsequence. This proves the standard normal limit.

The same argument for linear combinations shows that any fixed list of contrasts with vanishing maximum coefficients and convergent Gram matrix has a joint centered normal limit with that covariance, independent of the limit of $Z_*$.
\end{proof}

\smallskip\noindent\textit{Diagonal cells in the corner.}
Start with the indicator of $k$ diagonal cells divided by $\sqrt k$. Its projection onto the subspace supported in the corner with zero row and column sums has squared norm $1-2/h+k/h^2$, by subtracting the row and column averages and adding the grand average. This subspace lies in $\mathcal H$, so projecting onto $\mathcal H$ changes the unit vector by $O(h^{-1/2})$ in Euclidean norm. After renormalization its largest absolute coordinate is $k^{-1/2}+O(h^{-1/2})$. Theorem~\ref{linear} gives the assertion in Section~\ref{weighted}.

\begin{samepage}
\begin{corollary}[Equal Margins]\label{equal}
Let $X$ be uniform on $m\times m$ nonnegative integer tables with common row and column sum $d_m$, where $m\to\infty$ and $d_m/m\to C>0$. For any deterministic real $m\times m$ array $A=(a_{ij})$ put $Y_A=\sum_{ij}a_{ij}X_{ij}$ and
\[
 \widetilde a_{ij}=a_{ij}-\bar a_{i\cdot}-\bar a_{\cdot j}+\bar a_{\cdot\cdot},
 \qquad L(A)=\frac{\max_{ij}|\widetilde a_{ij}|}
                       {(\sum_{ij}\widetilde a_{ij}^2)^{1/2}},
\]
where bars denote averages and $\widetilde A\ne0$. Then
\[
 \Var Y_A\sim v(d_m/m)\sum_{ij}\widetilde a_{ij}^2,\qquad
 \frac{Y_A-\E Y_A}{\sqrt{\Var Y_A}}\Rightarrow N(0,1)
 \ \Longleftrightarrow\ L(A)\to0.
\]
\end{corollary}
\end{samepage}
\begin{proof}
Take $h=\lfloor\sqrt m\rfloor$, $n=m-h$ and $R=D=d_m$. This auxiliary split need not satisfy $D=Cn+O(1)$. Here $x=y=z=d_m/m$, $D_1=D_2=m v(x)$, $p=h/m$ and $\sigma=hnw_x/m$. Thus the means stay in a compact subinterval of $(0,\infty)$, $z\to C$, $\sigma\to\infty$, $\sigma/n\to0$, and the two ratios on the left of \eqref{ratios} are $n/m$ and $(n/m)^2$. These supply all the scale estimates in Sections~\ref{reduction}--\ref{expansion} used to prove Theorem~\ref{linear}. In particular the two linear terms in Section~\ref{expansion} vanish since $p\to0$ and $\sigma/n\to0$.

The projection of $w_x A$ is $w_x\widetilde A$, since $\widetilde A$ has zero line sums and $A-\widetilde A$ is a sum of row and column effects. By symmetry $\E X_{ij}=x$. The proof of Theorem~\ref{linear} therefore applies to $(Y_A-\E Y_A)/(w_x\norm{\widetilde A}_2)$, giving both conclusions.
\end{proof}

For the diagonal, $\widetilde a_{ij}=\one_{\{i=j\}}-1/m$ gives $L(A)=\sqrt{m-1}/m$. For the first row with its first cell omitted the residual is
$-(\one_{\{i=1\}}-1/m)(\one_{\{j=1\}}-1/m)$, so $L(A)=1-1/m$. Figure~\ref{projection-figure} gives a finite example.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.555cm,y=.51cm,font=\footnotesize]
\foreach \x/\elltext in {0/{A},7/{5\widetilde A},15/{A},22/{25\widetilde A}}{
 \begin{scope}[shift={(\x,0)}]
 \node[ink] at (2.5,5.63) {$\elltext$};
 \foreach \i in {1,...,5}{
  \foreach \j in {1,...,5}{
   \ifnum\x=0
    \pgfmathtruncatemacro{\val}{\i==\j ? 1 : 0}
   \fi
   \ifnum\x=7
    \pgfmathtruncatemacro{\val}{\i==\j ? 4 : -1}
   \fi
   \ifnum\x=15
    \pgfmathtruncatemacro{\val}{\i==1 ? (\j==1 ? 0 : 1) : 0}
   \fi
   \ifnum\x=22
    \pgfmathtruncatemacro{\val}{-(5*(\i==1)-1)*(5*(\j==1)-1)}
   \fi
   \ifnum\val>0 \fill[sea!18] (\j-1,5-\i) rectangle ++(1,1);\fi
   \ifnum\val<-1 \fill[rust!22] (\j-1,5-\i) rectangle ++(1,1);\fi
   \node[inner sep=0pt,font=\scriptsize] at (\j-.5,5.5-\i) {$\val$};
  }
 }
 \draw[step=1,ink!40,very thin] (0,0) grid (5,5);
 \draw[ink,thin] (0,0) rectangle (5,5);
 \end{scope}
}
\foreach \x in {5,20}{\draw[->,ink] (\x+.35,2.5)--(\x+1.65,2.5);}
\node[ink] at (6,7) {\textbf{Diagonal}};
\node[ink] at (21,7) {\textbf{Row with one cell omitted}};
\node at (6,-.89) {$L(A)=2/5$};
\node at (21,-.89) {$L(A)=4/5$};
\end{tikzpicture}
\caption{Double centering at $m=5$. Each arrow takes a coefficient array to a positive multiple of its residual, with the multiplier shown above the matrix. The diagonal spreads the squared norm over a growing set of cells. For the incomplete row the omitted cell carries a fraction $(1-1/m)^2$ of the residual squared norm.}\label{projection-figure}
\end{figure}

\subsection{Prescribed Totals and a Second Check on the Centering}\label{second}
A separate choice of product measure at each total gives a relative estimate even for rare values far outside the central window. Write $p(k),\Gam(k)$ for \eqref{p} and \eqref{gamma} evaluated at $x_k,y_k,z_k$ from Section~\ref{scalesection}.

\begin{corollary}[Prescribed Block Totals]\label{slice}
For each fixed $\delta>0$, uniformly over integers $0<k<\min(hR,nD)$ with $x_k,y_k\ge\delta$,
\[
 N_k=(1+o(1))\,e^{G(k)}\Gam(k)\exp\{c_C+F(p(k))\}.
\]
\end{corollary}
\begin{proof}
The product at $x_k,y_k,z_k$ has exactly the target expectations. Its mass on each table in $\mathcal A_k$ is $e^{-G(k)}$, since all four block totals are fixed. We have $y_k\le R/n$ and $z_k=C+O(h/n)$ uniformly. Apply the zero-displacement calculation of Section~\ref{expansion}, which requires no identity between the three means. Any sequence of eligible $k$ satisfies its bounds, giving uniformity.
\end{proof}

For instance, $k=\lfloor\alpha hn\rfloor$ with $0<\alpha<b$ is allowed, even if $\alpha$ differs from the limiting typical side mean. For $|k-s_0|\le L\sigma$ we can also use this formula to recover the direction and size of the shift. Here $p(k)-p=o(1)$ by the estimates in Lemma~\ref{tail} and $G(k)-G=-t_k^2/2+o(1)$. Along the segment the determinant contributes
\begin{align*}
 \sigma\frac{d}{dl}\log\Gam(l)
 &=\frac{\sigma(h-1)}{hD_1(l)}[v'(x_l)-v'(y_l)]
  +\frac{\sigma(n-1)}{nD_2(l)}[v'(z_l)-v'(y_l)]+o(1)\\
 &=\frac{v'(x)}{w_x}\,p\,\frac{\sigma}{hw_x}+o(1)
 =\beta(p)+o(1).
\end{align*}
The three unpowered factors in \eqref{gamma} cost $O(1/h)$ in the scaled derivative, and the bounded derivatives in the two numerators cost $O(\sigma/n)=o(1)$. For the last equality use \eqref{ratios} and observe that either $x$ tends to infinity or $p$ tends to zero. This recovers the linear term of \eqref{Nk}.

\section{Localization with Four Block Angles}\label{localization}
Our goal is Corollary~\ref{modulus}, the estimate needed for the change of means in Lemma~\ref{tail}. We first compute the Gaussian normalization. We then bound the product of characteristic functions near and away from the origin, allowing a fourth-order perturbation that will absorb the exponential weights.

Throughout this section and the next, $x$ is bounded below by a positive constant, while $y,z$ stay in a compact subinterval of $(0,\infty)$. We require $h\to\infty$ and $h=o(n)$ but no upper bound on $x$. Constants $K,c$ may vary and depend on these bounds and on the fixed cutoff $\epsilon$ below. The estimates for moduli do not require integral means of any sums.

\subsection{Coordinates and the Gaussian Integral}\label{coordinates}
Write $\mathbb T=\R/(2\pi\Z)$. Record the four block totals and every individual row and column sum except one per group on each side. Subtracting the recorded row sums of a group from the sum of its two block totals recovers the omitted row sum. The same argument recovers the omitted columns. Label the omitted vertices anchors. The result is a system of $2(h+n)$ integer statistics. In Fourier inversion use normalized Haar measure $d\mu$ on a torus with one angle per statistic. A cell $ij$ in block $ab$ has angle
\begin{equation}\label{theta}
 \theta_{ij}=\alpha_i+\alpha'_j+\gamma_{ab},
\end{equation}
where anchor angles $\alpha_i,\alpha'_j$ are set to zero. Each $\gamma_{ab}$ is an independent coordinate of the torus. Changing anchors preserves Haar measure since it subtracts an angle within a group and adds it to the relevant block angles, with an integral inverse. All cell angles vanish modulo $2\pi$ only at the origin, by testing anchor pairs and then single anchors.

We also need a reduced array with $r_a$ rows and $s_a$ columns remaining in group $a$, each between $.9m_a$ and $m_a$. Keep all cells between remaining vertices. Use the same coordinates with remaining anchors. On real space replace each list of row or column angles by its centered list $L_{ai}$ or $M_{bj}$, and put
$\tau_{ab}=\gamma_{ab}+\bar\alpha_a+\bar\alpha'_b$.
The quadratic form separates as
\begin{align}
 \mathcal Q&=\sum_e w_e^2\theta_e^2
 =\sum_a D_a^r\sum_i L_{ai}^2
 +\sum_b D_b^s\sum_j M_{bj}^2
 +\sum_{ab}r_as_b w_{ab}^2\tau_{ab}^2,\label{energy}\\
 D_a^r&=\sum_b s_b w_{ab}^2,\qquad D_b^s=\sum_a r_a w_{ab}^2.\notag
\end{align}
Use $d_0=\sum_a(r_a+s_a)$ real coordinates and the measure $d\theta/(2\pi)^{d_0}$. The Gaussian integral equals
\begin{equation}\label{core}
 \Gamma_0=\int_{\R^{d_0}}e^{-\mathcal Q/2}\frac{d\theta}{(2\pi)^{d_0}}
 =(2\pi)^{-d_0/2}
 \frac{\prod_a \sqrt{r_as_a}\,(D_a^r)^{-(r_a-1)/2}(D_a^s)^{-(s_a-1)/2}}
 {\prod_{ab}(\sqrt{r_as_b}\,w_{ab})}.
\end{equation}
Indeed for an anchored list of size $m$, the sum of centered squares has matrix $\mathrm{Id}-\one\one^{\mathsf T}/m$ in $m-1$ coordinates and determinant $1/m$. The change from $\gamma$ to $\tau$ is a translation at fixed lists. For the full array \eqref{core} equals $\Gam$ in \eqref{gamma}. As a normalization check,
\[
 \Gamma^{-2}(2\pi)^{-(2h+2n-1)}
 =D_1^{2h-2}D_2^{2n-2}
 \frac{c_{12}^2(c_{11}+c_{22})+2c_{11}c_{12}c_{22}}{h^2 n^2}.
\]
This follows from $\sigma^{-2}=\sum_{ab}c_{ab}^{-1}$ and agrees with the pinned margin determinant in \cite[(22)]{W2}. At the typical means when $R=D$ and $m=h+n$, the factor $\Gamma$ reduces to $(2\pi v(x))^{-(2m-1)/2}m^{-(m-1)}$, independently of the split.

Let $\nu$ be the associated normalized Gaussian law. The lists and the four constants in \eqref{energy} are independent. Each list is distributed as independent standard normals with their average subtracted, divided by the square root of its precision. In particular with $\xi_e=w_e\theta_e$,
\begin{equation}\label{lever}
 \E_\nu \xi_e^2=w_{ab}^2\left(\frac{1-1/r_a}{D_a^r}+\frac{1-1/s_b}{D_b^s}\right)
 +\frac1{r_as_b}
 \le \begin{cases} K/h & ab=11,\\ K/n &\text{otherwise}.\end{cases}
\end{equation}
In \eqref{lever}, the diagonal blocks use $D_a^r\ge s_a w_{aa}^2$ and $D_a^s\ge r_a w_{aa}^2$. On the sides both precisions are bounded below by a positive multiple of $n$. Thus the sum of the squared variance bounds is $O(1+h/n)=O(1)$. The covariance matrix $P$ of $\xi$ is an orthogonal projection. Indeed if $B$ maps the free coordinates to $\xi$, then $P=B(B^{\mathsf T}B)^{-1}B^{\mathsf T}$.

If $l_a$ vertices in group $a$ have been removed on the two sides together and $l=l_1+l_2$, then
\begin{equation}\label{remove}
 \Gamma_0/\Gam\le e^{Kl}\prod_a D_a^{l_a/2}.
\end{equation}
For example $0\le D_a-D_a^r\le\sum_b l_b w_{ab}^2$ and $D_a^r\ge .9D_a$. The sum of the corresponding log losses is bounded by $K\sum_{ab}m_a l_b w_{ab}^2/D_a\le Kl$. The diagonal terms use $D_a\ge m_aw_{aa}^2$, the others $D_a\gtrsim n$. Here and below $\gtrsim$ means a lower bound up to a fixed positive factor. Column losses obey the same estimate. Removing the powers in \eqref{core} gives the stated factors, and the ratios of group sizes are bounded.

\subsection{An Integrable Majorant}
Write $|t|_{\mathbb T}$ for circular distance to zero. For a small absolute $\eta>0$ set
\[
 b_w(t)=(1+4w^2\sin^2(t/2))^{-1/2},\quad
 M_w(t)=b_w(t)\exp\{\eta\min((w|t|_{\mathbb T})^4,1)\},\quad
 \mathcal M=\prod_e M_{w_e}(\theta_e).
\]
We choose $\eta$ so that $M_w\le b_w^{1/2}$, possible by $\sin(|t|_{\mathbb T}/2)\ge |t|_{\mathbb T}/\pi$. The fourth power permits perturbations of the product law without an exponential loss in the dimension.

Let $\co_\epsilon$ be the set where $w_e|\theta_e|_{\mathbb T}\le\epsilon$ for all cells. For $\epsilon$ small this is the image of the convex symmetric real set $|\xi_e|\le\epsilon$ with no overlap. Indeed the anchor cells bound $\gamma_{ab}$ by $\epsilon/w_{ab}$ in absolute value, and within the diagonal blocks the individual angles have representatives of size at most $2\epsilon/w_{aa}$. With these representatives no sum wraps around the circle. For instance, it suffices to take $5\epsilon<\pi\min_e w_e$. The same argument applies to the reduced array.

\begin{lemma}[Local Majorant]\label{box}
For every fixed $A>0$, for all sufficiently small fixed $\epsilon>0$, on the full or a reduced array,
\[
 \E_\nu\left[\one_{\co_\epsilon}\exp\left(A\sum_e \xi_e^4\right)\right]\le K_A,
 \qquad \int_{\co_\epsilon}\mathcal M\,d\mu\le K\Gamma_0 .
\]
In the second bound the required smallness of $\epsilon$ depends only on the positive lower bound for the weights.
\end{lemma}
\begin{proof}
Write $H=\sum_e\xi_e^4$ and $J_t=\E_\nu[\one_{\co_\epsilon}e^{tH}]$ for $0\le t\le A$. On the real lift let $\nu_t$ have density $\one_{\co_\epsilon}e^{tH}/J_t$ with respect to $\nu$. Its Lebesgue density is proportional to
\[
 e^{-\mathcal Q/4}F_t,\qquad
 F_t=\one_{\co_\epsilon}\exp(-\mathcal Q/4+tH).
\]
The Hessian of $tH$ on the lift is bounded above by $12A\epsilon^2 B^{\mathsf T}B$. Take $12A\epsilon^2\le1/2$. Then $F_t$ is even and log-concave, including its extension by zero off this convex set.

Let $\Sigma=(B^{\mathsf T}B)^{-1}$ in the free coordinates and let $L(\theta)=u^{\mathsf T}\theta$. Put $G_0(\theta)=e^{-\mathcal Q(\theta)/4}$. Completing the square gives
\[
 \E_{\nu_t} e^{sL}
 = e^{s^2 u^{\mathsf T}\Sigma u}
    \frac{(F_t*G_0)(2s\Sigma u)}{(F_t*G_0)(0)}
 \le e^{s^2\Var_\nu L}.
\]
Indeed the convolution is even and log-concave by Pr\'ekopa's theorem \cite[Theorem~7]{Pre}, hence maximal at zero. Integrating the resulting tail bound gives $\E_{\nu_t}L^4\le K(\Var_\nu L)^2$. Consequently
\[
 \frac{d}{dt}\log J_t=\E_{\nu_t}H\le K\sum_e P_{ee}^2=O(1)
\]
by \eqref{lever}. Integrate from $0$ to $A$ and use $J_0\le1$. For the second assertion, $\log M_{w_e}(\theta_e)\le-\xi_e^2/2+K\xi_e^4$ uniformly on the lift since $\inf_e w_e>0$. The first assertion at this fixed $K$ gives the result.
\end{proof}

\subsection{Outside the Central Region}
\begin{lemma}[Localization]\label{outer}
For each sufficiently small fixed $\epsilon>0$ there are $K,c>0$ such that
\[
 \int_{\co_\epsilon^c}\mathcal M\,d\mu\le K e^{-ch}\Gam,\qquad
 \int\mathcal M\,d\mu\le K\Gam .
\]
\end{lemma}
\begin{proof}
We first give the cruder estimates needed when an entire block has dispersed phases. For $w$ bounded below and $m$ large,
\begin{equation}\label{scalar}
 \int_{\mathbb T}\prod_{i=1}^m b_w(t+t_i)^{1/4}\,\frac{dt}{2\pi}
 \le K/(w\sqrt m)
\end{equation}
for any shifts. By H\"older it suffices to integrate $b_w^{m/4}$, and the sine lower bound reduces the integral to the beta integral for $(1+c w^2t^2)^{-m/8}$.

\smallskip\noindent\textit{One square.}
For a single square of side $m$ and weight $w$, with one block angle and two anchored lists, the Gaussian factor from the same calculation as \eqref{core} is
\[
 \gamma_m(w)=(2\pi)^{-(2m-1)/2} w^{-(2m-1)}m^{-(m-1)} .
\]
View the cells as edges of the complete bipartite graph on the rows and columns. On any spanning tree $T$ the $2m-1$ edge angles are independent uniform coordinates. Indeed the block angle can be absorbed into the row potentials, leaving one column potential fixed. The other potentials can then be recovered along the tree by additions and subtractions on $\mathbb T$.

Let $\mathcal T$ be the set of spanning trees. By symmetry, the proportion containing a given edge is $\pi_m=(2m-1)/m^2$. Thus
\[
 \mathcal M^{1/2}\le\prod_e b_w(\theta_e)^{1/4}
 =\prod_{T\in\mathcal T}
 \left(\prod_{e\in T} b_w(\theta_e)^{1/(4\pi_m)}\right)^{1/|\mathcal T|}.
\]
Apply H\"older to the tree products. Since $1/(4\pi_m)\ge m/8$, each one-dimensional integral costs at most $K/(w\sqrt m)$ by the beta integral above. Their product is at most $e^{Km}\gamma_m(w)$.

Call a block dispersed if more than $10^{-4}$ of its cells have $w_{ab}|\theta_e|_{\mathbb T}>\delta$, where $\delta>0$ will be chosen in terms of $\epsilon$. In a dispersed square, one half of the product saves $e^{-cm^2}$ by the sine bound, and the estimate just proved applies to the other half.

We also need the bound $\int\mathcal M\,d\mu\le K\gamma_m(w)$ without the factor $e^{Km}$. For the nondispersed case we use the cluster argument below, first with one group. Its only inputs are \eqref{scalar}, the local majorant and the cost of removing vertices. In fact for one group with $r$ rows and $s$ columns remaining, the Gaussian factor is
\[
 (2\pi)^{-(r+s-1)/2}(sw^2)^{-(r-1)/2}(rw^2)^{-(s-1)/2}/w.
\]
It satisfies \eqref{remove} with $D=m w^2$ and denominator $\gamma_m(w)$, and \eqref{lever} is $O(1/m)$, so Lemma~\ref{box} applies. This proves the one-square estimate independently of the following two-group argument.

\smallskip\noindent\textit{Dispersed blocks in the full array.}
Put $w=w_x$. We claim
\begin{equation}\label{crude}
 \int\mathcal M^{1/2}\,d\mu\le e^{Kn}\Gam,\qquad
 \int\mathcal M_{22}\prod_{ab\ne22}\mathcal M_{ab}^{1/2}\,d\mu\le e^{Kh}\Gam ,
\end{equation}
where $\mathcal M_{ab}$ denotes the product in one block. The second estimate keeps the ordinary square at full power. In either integral, integrate all variables outside the ordinary square first, at fixed ordinary lists.

If $hw^2\ge n$, integrate the two cross angles using \eqref{scalar} with $m=hn$. The remaining exceptional square costs at most $e^{Kh}\gamma_h(w)$, giving a bound $e^{Kh}\gamma_h(w)/(hn)$.
If $hw^2<n$, integrate the corner angle first at cost $K/(hw)$. Combine each of the $h-1$ free exceptional row angles with $\gamma_{12}$, keeping $\gamma_{12}$ itself as the angle for the anchor row. These $h$ angles are independent Haar coordinates. The $h$ exceptional column angles obtained with $\gamma_{21}$ are likewise independent. Apply \eqref{scalar} with $m=n$ to each. This gives a bound $e^{Kh}n^{-h}/(hw)$.

To compare both bounds with the required normalization, \eqref{gamma} gives exactly
\[
 \frac{\Gam}{\gamma_n(w_z)}
 =\frac{(2\pi)^{-h-1/2}D_1^{1-h}}{hnw\,v(y)}
   \left(\frac{D_2}{n v(z)}\right)^{1-n}.
\]
Since $D_2/(n v(z))=1+O(h/n)$, the last factor and its reciprocal are at most $e^{Kh}$. Dividing the preceding bounds by this ratio leaves at most $e^{Kh}$ times
\[
 \left(\frac{D_1}{hw^2}\right)^{h-1}\quad (hw^2\ge n),
 \qquad
 \left(\frac{D_1}{n}\right)^{h-1}\quad (hw^2<n).
\]
The base in each case is bounded. Integration on the ordinary square with the two one-square estimates proves \eqref{crude}. Dispersion of block $22$ costs $e^{-cn^2+Kn}$ relative to $\Gam$ by the first inequality. Dispersion of any other block costs at most $e^{-ch^2+Kh}$ by the second. In particular the latter estimate tends to zero even for $h=o(\log n)$.

\smallskip\noindent\textit{Clusters.}
Suppose no block is dispersed. In each diagonal block at least $.99m_a$ rows and $.99m_a$ columns have at least $.99m_a$ cells of scaled distance at most $\delta$. Choose one such row and column as new anchors in each group. For a fixed configuration a fraction at least $.99^{2g}$ of the tuples qualify, for $g=1$ or $2$ groups. Thus we may average the bounds for fixed qualifying anchors at constant cost. More precisely, bound the indicator of nondispersion by $.99^{-2g}$ times the average over anchor tuples of the indicator of nondispersion and qualification. This avoids a loss depending on $n$ for a single defect in the small group.

Measure row and column angles from the new anchors. A vertex is bad if its distance from its anchor exceeds $4\delta/w_{aa}$. Every qualifying row is within $2\delta/w_{aa}$ of the row anchor, by intersection of their near column sets. The same holds for columns, so at least $.99m_a$ vertices of each type remain good. Each block has at least one good-good cell of scaled distance at most $\delta$. Consequently all good-good cells have scaled distance at most $K\delta$ by the triangle inequality, since $w_{ab}/w_{aa}$ and $w_{ab}/w_{bb}$ are bounded. Choose $\delta$ so that $K\delta<\epsilon$. Outside $\co_\epsilon$ at least one vertex must be bad.

Fix a nonempty bad set and condition on the good angles and the block angles. Each anchor must have at least $.98m_a$ near neighbors among the good vertices of its group. This condition now depends only on the fixed coordinates. If it fails, the fiber is empty. Otherwise retain just the distance from each bad vertex to its anchor and drop the factors between bad vertices. The remaining integrals in the bad coordinates separate. For a bad row at distance $t>4\delta/w_{aa}$, at least $.98m_a$ good columns in its own group have phase distance at least $t/2$ in that row. Indeed these columns can be taken from the near columns of the anchor row. The column argument is identical. Thus half of the diagonal factors' exponent saves $e^{-cm_a}$. Integrating the remaining half over that coordinate costs at most $K/(w_{aa}\sqrt{m_a})$ by \eqref{scalar} using all good opposite vertices in the group. Alternatively, if $a=1$ and $hw^2<n$ in the two-group case, use its edges to good ordinary vertices instead, at cost $K/\sqrt n$. In each case the bound including the saving is
$K e^{-cm_a}/\sqrt{D_a}$.
Edges used for distinct bad vertices are disjoint.

The good integral is bounded by $K\Gamma_0$ by Lemma~\ref{box}. By \eqref{remove} the powers of the precisions cancel. Summing over nonempty bad sets costs at most
\[
 K\left[\prod_a(1+K e^{-cm_a})^{2m_a}-1\right]
\]
times the full Gaussian factor. This proves the one-square bound when $g=1$ and the claimed bound for $g=2$. Adding the central region proves the second assertion.
\end{proof}

\subsection{Real Exponential Weights}\label{realmarks}
Let $Y=(X-u)/w_u$ for one geometric variable $X$ of mean $u$, and let $\psi_u(\zeta)=\E\exp(\ii\zeta Y)$. In particular
\[
 \psi_u(w_ut)=\frac{\exp(-\ii u t)}{1+u(1-e^{\ii t})},\qquad
 |\psi_u(w_ut)|=b_{w_u}(t).
\]
For $u$ bounded below the log characteristic function near zero is analytic on a fixed disk with uniformly bounded derivatives through order five. Indeed $u/w_u\le1$, $1/w_u$ is bounded and $|u(e^{\ii\zeta/w_u}-1)|\le1/2$ on a sufficiently small disk.

\begin{lemma}[Exponential Tilt]\label{analytic}
For all real $t$ and small real $a'$,
\[
 |\psi_u(w_ut-\ii a')|\le e^{K(a')^2} M_{w_u}(t).
\]
\end{lemma}
\begin{proof}
Put $d=w_u^2(1-\cos t)$. For the logarithm of the modulus the derivative in $a'$ at zero equals
\[
 \frac1{w_u}\Re\left(\frac{q(u)e^{\ii t}}{1-q(u)e^{\ii t}}-u\right)
 =-\frac{1+2u}{w_u}\,\frac{d}{1+2d}.
\]
Its absolute value is at most $K\min((w_u|t|_{\mathbb T})^2,1)$ since $2d\le(w_u|t|_{\mathbb T})^2$ and $(1+2u)/w_u$ is bounded. The second derivative is bounded in absolute value by $q'/(w_u^2(1-q')^2)$ with $q'=q(u)e^{a'/w_u}$. For small $|a'|$, $1-q'\ge(1-q(u))/2$ by $u|e^{a'/w_u}-1|\le1/2$. Hence the bound is at most $4e^{a'/w_u}$, uniformly bounded. Use Taylor's inequality and $K|a'|b\le K_\eta(a')^2+\eta b^2$ with $b=\min((w_u|t|_{\mathbb T})^2,1)$.
\end{proof}

\begin{corollary}[Uniform Modulus Bound]\label{modulus}
Estimate \eqref{needed} holds.
\end{corollary}
\begin{proof}
Apply Fourier inversion for the augmented integer constraints to the exponentially weighted product. The absolute integrand is
$\prod_e|\psi_{u'_e}(w'_e\theta_e-\ii s f'_e)|$.
By Lemma~\ref{analytic} this is at most $e^{Ks^2\norm{f'}_2^2}\mathcal M'$ for sufficiently small $|s|$. Apply Lemma~\ref{outer}. Centering each cell in the characteristic function only changes an external phase.
\end{proof}

\section{Evaluation of the Central Integral}\label{expansion}
We now prove Lemma~\ref{central}. The proof has two steps. First we separate the moment generating function of the contrast, with no assumption that its coefficients tend to zero. Then we evaluate the cubic and quartic terms. The phase of the prescribed total enters the cubic calculation and determines the sign of the shift.
\subsection{The Displacement and the Contrast}
Return to the full array and \eqref{model}. Use the signs from Section~\ref{linearproof}. For $\ell=k-s_0$ the target displacement is zero on every recorded line and $\ell\epsilon_{ab}$ on the block totals. Fourier inversion gives
\begin{equation}\label{inversion}
 \E_Q[\one_{\mathcal A_k}e^{sY_f}]
 =\int \exp\left(-\ii\ell\sum_{ab}\epsilon_{ab}\gamma_{ab}\right)
          \prod_e\psi_{u_e}(\xi_e-\ii s f_e)\,d\mu .
\end{equation}
The complete integrand is periodic since the targets are integers. The preceding majorant applies for all sufficiently small $|s|$ since $\norm f_\infty\le K$. Thus the exterior contributes $o(\Gam)$. On the central region
$\sum\epsilon_{ab}\gamma_{ab}=\sum\epsilon_{ab}\tau_{ab}$,
since the signs sum to zero along each row and column of the two by two array.

Write
\[
 \rho(u)=\frac{1+2u}{w_u},\qquad \lambda(u)=6+\frac1{v(u)},\qquad
 P_3=\sum_e \rho(u_e)\xi_e^3,\quad P_4=\sum_e\lambda(u_e)\xi_e^4 .
\]
The expansion obtained by differentiating the geometric characteristic function is
\[
 \log\psi_u(\zeta)=-\zeta^2/2-\ii\rho(u)\zeta^3/6
                  +\lambda(u)\zeta^4/24+O(|\zeta|^5)
\]
on a fixed small disk. Let $\nu$ be the full Gaussian from \eqref{energy}. Then on the central region, in $\nu$-probability,
\begin{equation}\label{expand}
 \sum_e\log\psi_{u_e}(\xi_e-\ii s f_e)+\tfrac12\mathcal Q
 =\log M_f(s)-\ii P_3/6+P_4/24+o_{\nu}(1).
\end{equation}
Here $o_\nu(1)$ denotes convergence to zero in probability and $O_\nu(1)$ denotes boundedness in probability. We give details since a mixed cubic term can survive if a block total has not been removed.

Take the branch $L_u=\log\psi_u$ with $L_u(0)=0$. Choose $\epsilon$ and $|s|$ so that $\epsilon+|s|K$ lies inside the common disk of analyticity. We keep the pure mark exactly, since
\[
 \sum_e L_{u_e}(-\ii s f_e)=\log M_f(s)
\]
and even a single nonvanishing coefficient can contribute beyond fourth order. To control mixed terms, use
\[
 L_u(v+w)-L_u(v)-L_u(w)
 =-vw-\tfrac{\ii\rho(u)}2(v^2w+vw^2)
 +O\big(|vw|(|v|+|w|)^2\big).
\]
This follows by integrating $L_u''$ twice on the two segments, for $|v|+|w|$ sufficiently small. Take $v=\xi_e$, $w=-\ii s f_e$. The sum of the quadratic cross terms vanishes since $\sum f_e\xi_e=0$ by \eqref{contrastdef}. The term $\sum_e\rho(u_e) f_e\xi_e^2$ has zero mean by \eqref{lever} and the block sums. With $b_e=\rho(u_e) f_e$ its variance is
\[
 2\sum_{e,e'} b_e b_{e'}P_{ee'}^2
 \le 2\norm b_2^2\max_e P_{ee}=o(1).
\]
Indeed Wick's formula gives $\Cov_\nu(\xi_e^2,\xi_{e'}^2)=2P_{ee'}^2$. Since $P$ is a symmetric projection, $\sum_{e'}P_{ee'}^2=P_{ee}$. Applying $2|b_e b_{e'}|\le b_e^2+b_{e'}^2$ gives the sharper upper bound $2\sum_e b_e^2P_{ee}$. Also $\sum f_e^2\E_\nu|\xi_e|=O(h^{-1/2})$. For the mixed remainder,
\[
 \sum_e|f_e|\E_\nu|\xi_e|^3
 \le K\norm f_2\Big(\sum_e P_{ee}^3\Big)^{1/2}=O(h^{-1/2}),
 \qquad
 \sum_e |f_e|^3 \E_\nu|\xi_e|=O(h^{-1/2}).
\]
The remaining mixed product is bounded by the sum of these two, since $2|f_e|^2|\xi_e|^2\le |f_e||\xi_e|^3+|f_e|^3|\xi_e|$. Finally
$\E_\nu\sum_e|\xi_e|^5\le K(\max_e P_{ee})^{1/2}\sum_e P_{ee}^2=O(h^{-1/2})$ by \eqref{lever}. This proves \eqref{expand} without assuming that the largest coefficient vanishes.

The central region has $\nu$-probability tending to one by \eqref{lever} and Gaussian tails, using $h^2$ cells for the $K/h$ bound and at most $3n^2$ for $K/n$. On this region the modulus of the exponential of the left side of \eqref{expand} is at most $\exp(K_s+K\sum\xi_e^4)$ by Lemma~\ref{analytic}. Thus the restricted integrand after Gaussian normalization is bounded in $L^2(\nu)$ by Lemma~\ref{box}, choosing the coefficient before fixing $\epsilon$. This gives uniform integrability even if a coefficient of $f$ stays away from zero.

\subsection{The Cubic and Quartic Terms}
Write $p_1=p$, $p_2=nv(z)/D_2$, $w_a=w_{aa}$, $\rho_a=\rho(u_{aa})$, $\lambda_a=\lambda(u_{aa})$. By \eqref{energy},
\[
 L_{ai}=\frac{G_{ai}-\bar G_a}{\sqrt{D_a}},\quad
 M_{bj}=\frac{G'_{bj}-\bar G'_b}{\sqrt{D_b}},\quad
 \tau_{ab}=\frac{V_{ab}}{\sqrt{c_{ab}}},
\]
in distribution, with independent lists of independent standard normals and four further independent standard normals $V_{ab}$. Let
$H_a=m_a^{-1/2}\sum_i(G_{ai}^3-3G_{ai})$ and define $H'_a$ analogously.
Then
\begin{align}
 P_3&=\sum_{a=1}^2\rho_a\left[p_a^{3/2}(H_a+H'_a)+6p_a V_{aa}\right]+o_\nu(1),\label{cube}\\
 P_4&=12\sum_{a=1}^2\lambda_a p_a^2+o_\nu(1).\label{quartic}
\end{align}

In a diagonal square of size $m=m_a$ the standardized array has entries
\[
 \sqrt{p_a/m}\,(G_{ai}-\bar G_a+G'_{aj}-\bar G'_a)+V_{aa}/m .
\]
In its cube sum the pure contrast terms give the two $H$ terms by
$\sum_i(G_i-\bar G)^3=\sum_i(G_i^3-3G_i)+O_\nu(1)$, which follows by expanding and using $\sum_i(G_i^2-1)=O_\nu(\sqrt m)$. The mixed terms with a single centered list sum to zero. The term linear in $V_{aa}$ gives $6p_aV_{aa}+o_\nu(1)$ by the law of large numbers for the squares. The pure constant term is $V_{aa}^3/m$. In the fourth powers the unprimed, primed and mixed even terms contribute $3,3,6$ times $p_a^2$, up to $o_\nu(1)$. Terms involving the constant vanish by H\"older since $m^2(V_{aa}/m)^4=o_\nu(1)$.

On block $12$, the unscaled cube sum is
\[
 n\sum_i L_{1i}^3+h\sum_j M_{2j}^3+
 3\tau_{12}\left(n\sum_i L_{1i}^2+h\sum_j M_{2j}^2\right)
 +hn\tau_{12}^3 .
\]
Expanding the centered cubes as above gives
\[
 \sum_i L_{ai}^3=O_\nu(\sqrt{m_a}/D_a^{3/2}),\qquad
 \sum_i L_{ai}^2=O_\nu(m_a/D_a).
\] The column lists satisfy the same bounds. Since $D_a\gtrsim n$ and $\tau_{12}=O_\nu((hn)^{-1/2})$, the four terms are respectively
$O_\nu(\sqrt{h/n})$, $O_\nu(h/n)$, $O_\nu(\sqrt{h/n})$ and $O_\nu((hn)^{-1/2})$. The fourth-power sum has expectation $O(h/n)$ by \eqref{lever}. The bounded weights and the transposed calculation give \eqref{cube}--\eqref{quartic}.

\subsection{The Surviving Linear Term}
\begin{proof}[Proof of Lemma~\ref{central}]
Divide \eqref{inversion} by $\Gam$ and restrict to $\co_\epsilon$, with error $o(1)$. In the Gaussian coordinates of \eqref{energy} the remaining expression is the $\nu$-expectation of
\[
 \one_{\co_\epsilon}\exp\left\{
 -\ii\sum_{ab}\frac{\ell\epsilon_{ab}}{\sqrt{c_{ab}}}V_{ab}
 +\sum_e L_{u_e}(\xi_e-\ii s f_e)+\tfrac12\mathcal Q\right\},
\]
where the expression is set to zero outside the lift. Its absolute second moment is bounded by the estimate following \eqref{expand}. The variables $H_a,H'_a$ converge jointly to independent centered normals of variance six, independently of the $V_{ab}$, by the ordinary central limit theorem and $\E(G^3-3G)^2=6$ for $G\sim N(0,1)$.

For any sequence of allowed $f,k$, the numbers $\ell/\sqrt{c_{ab}}$ are bounded by $L$, and $\log M_f(s)$ is bounded by the product estimate preceding Lemma~\ref{central}. Take a subsequence along which these and the other bounded coefficients in \eqref{cube}--\eqref{quartic} converge. By \eqref{expand}--\eqref{quartic} the displayed random variable converges in distribution on that subsequence. Uniform integrability allows passage to expectations. The two Hermite sums in square $a$ contribute $-\rho_a^2p_a^3/6$ to the exponent, since their combined limiting variance is $12$. The remaining Gaussian factors come from the four $V_{ab}$. Writing the result with the finite coefficients, we obtain $e^{\mathcal E}+o(1)$, where
\begin{align*}
 \mathcal E
 &=\log M_f(s)
   +\sum_a\left(\frac{\lambda_a p_a^2}{2}-\frac{\rho_a^2 p_a^3}{6}\right)
   -\frac12\sum_{ab}
   \left(\frac{\ell\epsilon_{ab}}{\sqrt{c_{ab}}}
             +\one_{a=b}\rho_a p_a\right)^2\\
 &=\log M_f(s)-\frac{t_k^2}{2}
   +\sum_a\left(p_a^2-\frac{\rho_a^2 p_a^3}{6}\right)
   +t_k\sigma\sum_a\frac{\rho_a p_a}{m_aw_a}.
\end{align*}
Here $\lambda_a-\rho_a^2=2$ and $\sum c_{ab}^{-1}=\sigma^{-2}$. The positive sign in the last term comes from the negative changes in both diagonal totals.

Since $p_2\to1$ and $z\to C$, the second square gives $c_C$ in the constant term. Its linear contribution vanishes since $\sigma/n\to0$. For the first square, $p/v(x)=h/D_1=o(1)$ and $\rho_1^2=4+1/v(x)$. Thus its constant term is $F(p)+o(1)$. Since $p(\rho_1-2)=p/[v(x)(\rho_1+2)]=o(1)$, \eqref{ratios} gives the linear coefficient $\beta(p)+o(1)$. The conclusion holds along every such subsequence, proving uniformity. The computation at $\ell=0$ also applies whenever the means give the integral targets and obey the bounds of Section~\ref{localization} with $z\to C$, as used in Section~\ref{second}.
\end{proof}

\clearpage
\section{From Contrasts to the Corner Process}\label{process}
\subsection{Removing the Row and Column Averages}
For $0\le s\le1$, write $b_i(s)$ for the linear interpolation in $s$ of $\one_{i\le hs}$ on the grid, and $a_i(s)=b_i(s)-s$. Then $\sum_i a_i(s)=0$ and
\[
 K_h(s,s')=\frac1h\sum_{i=1}^h a_i(s)a_i(s')
 \longrightarrow K(s,s')
\]
uniformly, by agreement at grid points and continuity. Define
\begin{align*}
 W_h(s,t)&=\frac1{hw_x}\sum_{i,j\le h}a_i(s)a_j(t)(X_{ij}-x),\\
 B_{1h}(s)&=\frac1{\sqrt h\,d}\sum_i a_i(s)T_i,\qquad
 B_{2h}(t)=\frac1{\sqrt h\,d}\sum_j a_j(t)U_j .
\end{align*}
The first field is already a contrast in the sense of \eqref{contrastdef}. To write the first path as a contrast, use the fixed row sums to obtain
\begin{equation}\label{resid}
 T_i-ny=p\sum_{j>h}(X_{ij}-y)
             -(1-p)\sum_{j\le h}(X_{ij}-x).
\end{equation}
As an identity this is asserted on $\mathcal A$. The weighted sum of the right sides defines a linear statistic under $Q$ as well. Its coefficient $f$ in standardized units on exceptional row $i$ is $a_i(s)/(\sqrt h\,d)$ times $pw_y$ on the side and $-(1-p)w_x$ on the corner, and is zero on ordinary rows. The weighted row sum is zero by $pnv(y)=(1-p)hv(x)$. Column and block sums vanish by $\sum_i a_i(s)=0$. Use the transpose for the other path.

These three families are mutually orthogonal in coefficient space. Indeed the common support of the two paths is the corner, where the inner product factors through two zero sums. The field has zero row and column sums on the corner. The Gram kernel of the field is $K_h(s,s')K_h(t,t')$. For each path it is $K_h$, because
$p^2nv(y)+(1-p)^2hv(x)=d^2$. The field coefficients have absolute values at most $1/h$ and the path coefficients are bounded by $1/h$ on the corner and $1/\sqrt{hn}$ on the sides. The joint conclusion in the proof of Theorem~\ref{linear} gives finite-dimensional convergence to $W^\circ,B_1,B_2$, independently of the centered standardized total.

\subsection{Tightness and the Endpoint}
\begin{proof}[Proof of Theorem~\ref{field}]
For $s'\ge s$ the differences $b_i(s')-b_i(s)$ belong to $[0,1]$ and sum to $h(s'-s)$. Subtracting their mean decreases the sum of squares. Hence
\[
 h^{-1}\sum_i(a_i(s')-a_i(s))^2\le s'-s .
\]
It follows from the Gram formulas that the squared norm of the coefficient increment is at most $|s-s'|$ for either path and at most $2(|s-s'|+|t-t'|)$ for the field, by changing one coordinate at a time. The sixth moment bound of Proposition~\ref{contrast} gives the cube of these bounds up to a constant. The continuous-process tightness criterion of Kolmogorov applies in dimensions one and two since $3>2$, and all processes vanish at the origin. Equivalently, on the dyadic grid of level $j$ the probability of any nearest-neighbor increment exceeding $2^{-j/12}$ is at most $K 2^{2j}2^{-3j}2^{j/2}$. Summing and chaining along dyadic approximations gives a uniform modulus of continuity in probability.

Expand $b_i(s)b_j(t)$ in the definition of $Z_h$. The full row, column and block identities give exactly
\[
 Z_h(s,t)= W_h(s,t)-\sqrt{1-p}\,[tB_{1h}(s)+sB_{2h}(t)]
          -st\,\frac{\sigma}{hw_x}\frac{S-s_0}{\sigma}.
\]
Apply joint convergence and \eqref{ratios}. Finally $\E X_{11}-x=-(\E S-s_0)/h^2$ by symmetry, so centering at the true mean cancels the limiting drift.
\end{proof}

On the diagonal, put $v_t=t(1-t)$. The variance in \eqref{sheet} is
\begin{equation}\label{diag}
 v_t^2+2(1-p_0)t^2 v_t+\frac{1-p_0}{1+p_0}t^4 .
\end{equation}
The three terms come from the tied-down sheet, the two bridges and the common total.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=8.5cm,y=3.7cm,font=\small]
\foreach \i in {0,0.5,1}{
 \draw[gray!25] (0,\i)--(1,\i);
 \node[left] at (0,\i) {$\i$};}
\draw[ink,->] (0,0)--(1.06,0) node[right] {$t$};
\draw[ink,->] (0,0)--(0,1.11);
\foreach \i in {0,0.25,0.5,0.75,1}{\draw[ink] (\i,0)--++(0,-.018) node[below] {$\i$};}
\draw[sea,very thick] plot[domain=0:1,samples=100] (\x,{\x*\x});
\draw[rust,very thick,dashed] plot[domain=0:1,samples=100] (\x,{\x*\x*((1-\x)*(1-\x)+4/3*\x*(1-\x)+.5*\x*\x)});
\draw[ink,very thick,densely dotted] plot[domain=0:1,samples=100] (\x,{\x*\x*(1-\x)*(1-\x)});
\node[sea,left] at (.82,.80) {$p_0=0$};
\node[rust,right] at (1,.5) {$p_0=1/3$};
\node[ink] at (.8,.13) {$p_0=1$};
\end{tikzpicture}
\caption{Limiting variance of $Z_h(t,t)$ from \eqref{diag}. Below threshold (solid) it is $t^2$. At the center (dashed) the endpoint retains half that variance. Above threshold (dotted) it is $t^2(1-t)^2$.}
\end{figure}

\subsection{Two Consequences for Individual Lines and Entries}
\begin{corollary}[Accumulated Covariance]\label{row}
In the setting of Theorem~\ref{main},
\[
 \frac{\Var T_1}{d^2}=1+o(1),\qquad
 \frac{h}{d^2}\Cov(T_1,T_2)=-\frac{p}{1+p}+o(1),\qquad
 \frac{h}{d^2}\Cov(T_1,U_1)=\frac1{1+p}+o(1).
\]
\end{corollary}
\begin{proof}
Use \eqref{resid} with weights $(\one_{i=1}-1/h)/d$ to represent $(T_1-S/h)/d$ by a contrast. Its squared norm is $1-1/h$ and its maximum coefficient is at most $1/\sqrt h$. Proposition~\ref{contrast} gives variance tending to one, and $\Var(S/h)/d^2=O(1/h)$ by \eqref{ratios} and Theorem~\ref{main}. By separate permutations of the rows and columns,
\[
 \Var S=h\Var T_1+h(h-1)\Cov(T_1,T_2)=h^2\Cov(T_1,U_1)
\]
and the claims follow from \eqref{ratios}.
\end{proof}

\newpage
\begin{corollary}[Mean of a Corner Entry]\label{bias}
For $R-an=o(\sqrt{hn})$,
\[
 x-\E X_{11}\sim \frac{\sqrt{v(a)}}{3\sqrt2}\,\frac{\sqrt n}{h^{3/2}}.
\]
In particular this difference diverges for $h=o(n^{1/3})$, tends to a positive constant for $h\sim n^{1/3}$ and tends to zero for $h/n^{1/3}\to\infty$.
\end{corollary}
\begin{proof}
Divide $\E S-s_0\sim(\sqrt2/3)\sigma$ by $h^2$ and use Table~\ref{regimes}. The error relative to $x$ still tends to zero since $x\sim\sqrt{nv(a)/(2h)}$.
\end{proof}

\subsection{A Finite Check on the Sign}
The shift in Corollary~\ref{bias} need not have the predicted sign at a given finite size. For $D=1$ there is a short exact calculation. For a vector $u$ write $u!=\prod_i u_i!$, and let $M(r,c)$ count square tables with the indicated margins. For $0\le k\le\min(n,hR)$,
\begin{equation}\label{finite}
 N_k=\frac{(n!)^2}{(n-k)!}
 \sum_{\substack{u,v\in\{0,\ldots,R\}^h\\\sum u_i=\sum v_i=k}}
 \frac{M(R\one-u,R\one-v)}{u!\,v!}.
\end{equation}
Indeed the upper rectangle uses $k$ distinct ordinary columns in groups of sizes $u_i$. The lower rectangle independently uses $k$ distinct ordinary rows in groups of sizes $v_i$. The remaining ordinary square has $(n-k)!$ completions.

Take $n=120$, $R=12$. With $C=1/120$ we have $a=1/10$, so $R=an$. The middle column is rounded to ten decimal places. The last column gives strict rational bounds.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
$h$ & $\E S$ & Interval containing $\E S-s_0$\\
\midrule
2 & $17.2188276494$ & $(0.0306821,\phantom{-}0.0306822)$\\
3 & $23.7310782533$ & $(-0.0131932,-0.0131931)$\\
\bottomrule
\end{tabular}
\end{center}
Here are details for reproducing the bounds with rational arithmetic. Extend $M$ to rectangular tables. Use $M(\varnothing,0)=1$, set incompatible counts to zero and otherwise apply
\[
 M(r,c)=\sum_{\substack{w\in\Z^{\# c},\ 0\le w\le c\\\sum_jw_j=r_1}}
 M((r_2,\ldots),c-w),
\]
where $\# c$ is the length of $c$. Compute $\mu=\sum kN_k/\sum N_k$ from \eqref{finite}. To test a proposed endpoint $d_0$, put $l=\mu-d_0$. Clearing the positive denominators in $q(x_l)q(z_l)-q(y_l)^2$ gives
\[
 (hR-l)(n-l)(hn+l)^2-l^2(h^2+hR-l)(n^2+n-l).
\]
Substitution gives a negative sign at each lower endpoint and a positive sign at each upper endpoint. Since $G'$ is strictly decreasing with zero $s_0$ by \eqref{curvature}, these signs bracket $\mu-s_0$. The examples illustrate a finite-size change of sign. They give no rate of convergence in Corollary~\ref{bias}.

\subsection*{Further Questions}
How far towards $k=0$ does the relative estimate in Corollary~\ref{slice} extend? When $k=o(hn)$ the side mean tends to zero, and the uniform lower bound on the weights in Section~\ref{localization} fails. A second question concerns the boundary term in \eqref{sheet} for several exceptional groups. With $g$ groups on each side, the block totals have $(g-1)^2$ degrees of freedom after fixing their margins. Which combinations of these totals contribute to the limiting drift?

\medskip\noindent\textbf{Use of AI tools.}
OpenAI's Codex was used to develop and check the mathematical arguments, review related work, draft the text, and prepare the figures and verification code.

\small
\phantomsection

\end{document}